\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=10mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor,fancyhdr,microtype,hyperref}
\definecolor{navy}{HTML}{18354C}\definecolor{sea}{HTML}{00685F}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={Elementary divisors in faithful and pro-q towers of hyperbolic three-manifolds}}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.5ex plus -.8ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\Large\bfseries\sffamily\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.8ex plus -.7ex minus -.2ex}{.65ex plus .2ex}{\normalfont\large\bfseries\sffamily\color{sea}}}
\makeatother
\newtheoremstyle{clean}{7pt}{6pt}{\normalfont}{}{\color{navy}\bfseries}{.}{.5em}{}
\theoremstyle{clean}\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\OO}{\mathcal O}\newcommand{\GG}{\Gamma}

\newcommand{\Tor}{\operatorname{Tor}}\newcommand{\cok}{\operatorname{coker}}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\la}{\langle}\newcommand{\ra}{\rangle}
\newcommand{\leg}[1]{\smallskip\noindent{\bfseries\color{sea}#1.}\enspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\noindent{\color{sea}\sffamily\bfseries GEOMETRIC TOPOLOGY\quad / \quad HOMOLOGY GROWTH}\par
\vspace{2mm}
\noindent{\sffamily\bfseries\color{navy}\fontsize{21}{25}\selectfont
Elementary divisors in faithful and pro-q\\[2pt] towers of hyperbolic three-manifolds\par}
\vspace{2mm}
\noindent For a fixed closed hyperbolic surface bundle and infinitely many primes \(p\), a faithful standard congruence tower can have order \(D^{4/5}\) elementary divisors of \emph{exactly} any preassigned order \(p^s\) at degree \(D\). A second construction separates the multiplicity of a fixed cyclic summand from the size and prime support of a single large cyclic summand, at every sufficiently deep step of a residual chain. Both constructions use the same two twists.
\section{Results}
Write \(T(Y)=\Tor H_1(Y;\Z)\) and \(b_k(Y)=\dim_k H_1(Y;k)\) for a field \(k\). Put \(m_{p,s}(Y)=\mult_{\Z/p^s}T(Y)[p^\infty]\) in the elementary divisor decomposition. For this paper, a standard tower for \(\rho\colon\pi_1M\to\GL_b(\Z_p)\) uses the kernels of reduction modulo \(p^n\) of this one representation. Write \(D_n\) for the degree over \(M\).
\begin{thm}[Prescribed exact order]\label{A}
There exists a closed connected oriented hyperbolic three-manifold \(M\) with the following property. For infinitely many primes \(p\), for every integer \(s\ge1\), there is an injective \(\rho_{p,s}\) with standard tower \(M_{n,s}\) such that, for all sufficiently large \(n\),
\[
 D_{n,s}=c_p\,p^{5n+s},\qquad
 m_{p,s}(M_{n,s})\asymp_p p^{4n},\qquad
 b_{\F_p}(M_{n,s})\asymp_p p^{4n}.
\]
The bounds in \(p^{4n}\) and the starting level are uniform in \(s\). At fixed \(n\) these covers form a second tower, with successive degrees \(p\). Beyond a fixed \(s_0(p)\), each extra step in \(s\) adds one to \emph{every} finite positive \(p\)-exponent and leaves the rational Betti number unchanged.
\end{thm}
In particular \(b_{\F_p}-b_{\Q}\asymp_{p,s}D_{n,s}^{4/5}\). The image has analytic dimension five. For all sufficiently large primes, the same assertion holds with \(5,4\) replaced by \(h+1,h\) for an integer \(h=h(p)\ge1\) determined by the congruence indices. The dimension-five assertion uses a choice of places of degree one. The representation varies with \(s\).
\par The constraint of faithfulness is essential to the scope of this example. The ratio \(b_{\F_p}/D_{n,s}\) tends to zero at fixed \(s\), in agreement with Calegari--Emerton \cite[Conjecture 1.2]{CE}. The result concerns integral structure at their sublinear scale. No asymptotic expansion of a general Iwasawa module is used.

\subsection{Why the order can be chosen exactly}
The calculation starts with a quadratic term in a one-variable trace. After taking a suitable power of the monodromy, this term gives valuation \(2p^{a_*}\) in characteristic \(p\). At a primitive character of order \(p^k\), the ramification index is \((p-1)p^{k-1}\). Raising the operator to a further \(p\)-power puts its valuation strictly between the integral levels \(s\) and \(s+1\). Eigenvalues alone would not count the integral factors. Proposition~\ref{lattice} keeps a lattice on an invariant summand, with an explicit loss for passing from the primitive character back to the full cover. Lemma~\ref{smith} uses the remaining room between levels to count only the factors of order \(p^s\).
\newpage
\begin{thm}[Two sizes of cyclic summands in one chain]\label{B}
Let \(q\) be a prime, \(L\ge2\) an integer prime to \(q\), and \(f\colon\mathbb N\to(0,\infty)\) any function tending to infinity. There is a closed oriented hyperbolic genus-two bundle \(M=M(q,L)\), independent of \(f\), admitting a nested normal chain \(M_i\) of degree \(D=q^i\), cofinal for the pro-\(q\) topology with trivial intersection. At every sufficiently large \(i\) the following assertions hold simultaneously.
\begin{enumerate}
\item There is a direct summand of \(T(M_i)\) of the form
\[
   (\Z/L)^{u_i}\oplus\Z/B_i,\qquad
   u_i\ge D/f(D),\quad \log B_i\ge D/f(D),\quad (B_i,qL)=1 .
\]
Every prime divisor of \(B_i\) is at least \((D/f(D))^{1/b}\) for an explicit constant \(b=b(q,L)\). For \(q=2,3\) one can take \(b=1\).
\item Uniformly over all fields \(k\) of characteristic zero or characteristic not dividing \(L\),
\[
 b_k(M_i)\le f(D).
\]
\item For each fixed prime \(\ell\), including divisors of \(L\),
\[
  \lim_{i\to\infty}\frac{\log |T(M_i)[\ell^\infty]|}{q^i}=0 .
\]
For each fixed \(\ell\nmid qL\) the numerator is eventually at most \(f(D)\).
\end{enumerate}
Every \(M(q,L)\) here can also be used in Theorem~\ref{A}.
\end{thm}
For example, with \(q=2,L=3\) and \(f(D)=\log\log(D+16)\), the number of direct factors of order three is at least \(D/f(D)\), while the first Betti numbers in all other characteristics are at most \(f(D)\). There is also a single cyclic factor of order at least \(\exp(D/f(D))\) supported on primes at least \(D/f(D)\). The bound leaves open whether the log of its order divided by the degree can stay bounded away from zero.

\subsection{Comparison and proof structure}
Calegari--Emerton \cite[Theorem 1.1 and Examples 5.6--5.7]{CE} and Bergeron--Linnell--L\"uck--Sauer \cite[Theorem 1.4]{BLLS} concern Betti growth. Sun \cite{Sun} and Chu--Groves \cite{CG} supply virtual homological torsion. Friedl \cite{Friedl} treats rates for Betti numbers and ranks in filtrations. Silver--Williams \cite{SW} study torsion in cyclic covers. Chen \cite[Theorem 11.1, v1]{Chen} obtains a positive normalized log of total torsion away from prescribed finite sets of primes, including in a pro-\(q\) version. The assertions here concern exact order at the faithful congruence scale and simultaneous control of individual summands, their multiplicities, and all other characteristics along a complete chain. These comparisons are not proof inputs.

Section~2 gives the common surface. Sections~3--5 prove Theorem~\ref{A} by tracking a root valuation through a growing family of lattices. Sections~6--8 prove Theorem~\ref{B} by a highest-coefficient calculation and primitive characters. Neither proof presupposes the other.

\section{A genus-two bundle and its cyclic characters}\label{surface}
Fix \(r\ge4,L\ge1,d\ge1\). Glue \(r\) unit squares by translations. Right neighbors are given by \(h=(0\,1\,\cdots\,r-1)\), top neighbors by \(v=(0\,1\,r-1\,r-2\,\cdots\,2)\). Let \(a,b\) be the rightward and upward midline cores. They are simple and intersect positively in the \(r\) centers. Denote the edges of their union by \(a_i:i\to hi\) and \(b_i:i\to vi\). With \(w=v^{-1}h^{-1}vh\), the successive four-edge segments of the complementary faces are
\[
 W_i=a_i b_{hi} a_{h^{-1}vhi}^{-1} b_{wi}^{-1}.
\]
They follow the cycles of \(w=(0\ r-1\ 2)\), with all other indices fixed. Indeed the faces are the unions of the square quadrants around the vertex classes. There are \(r-2\) disks and Euler characteristic \(-2\). Write \(S\) for this closed surface, \(F=\pi_1(S,0)\).
\par Put \(n_0=0,\ n_i=r-i\) for \(1\le i<r\). Assign zero to \(a_i\) and \(\delta_i=n_{vi}-n_i\) to \(b_i\). The list of \(\delta_i\) is \(r-1,2-r,2-r,1,\ldots,1\). On \(W_i\) the value is \(\delta_{hi}-\delta_{wi}\), zero on the fixed points of \(w\) and summing to zero on its three-cycle. This defines \(\chi:F\to\Z\), primitive by returning from a weight-one edge along \(a\). Both cores have value zero.
\par Write \(A_i,B_i\) for one full turn on \(a,b\) starting at \(i\). Use the two twists \(H,V\) whose maps on the graph, up to homotopy relative to the crossings, are
\[
 H:b_i\longmapsto A_i^L b_i,\quad H:a_i\longmapsto a_i,\qquad
 V:a_i\longmapsto B_i^L a_i,\quad V:b_i\longmapsto b_i .
\]
Use a thin strip on the outgoing side of each core, winding the transverse arc \(L\) times positively. This gives the stated substitutions, fixes the vertices and preserves the edge cocycle exactly. Let \(g=HV\), with \(V\) applied first, and \(\psi=g^d\). Write \(M(r,L,d)\) for its mapping torus and \(\GG=F\rtimes_\psi\la t\ra\) with \(txt^{-1}=\psi(x)\). Extend \(\chi(t)=0\), and write \(\eta(F)=0,\eta(t)=1\).
\par In the horizontal and vertical cylinders of circumference \(r\) and width one, spreading each twist across the width gives affine representatives with off-diagonal entries \(rL\) in the upper and lower shear respectively. Their product has trace \(2+r^2L^2>2\). The eigenline foliations with transverse Euclidean measures are scaled by reciprocal factors, with a six-prong singularity at the sole angle-\(6\pi\) vertex. This gives a pseudo-Anosov representative of the unmarked mapping class. Isotopy does not change the mapping torus. The hyperbolization theorem for closed pseudo-Anosov bundles \cite[Theorem 0.1, \S5]{Th} (also \cite[Theorem 1.3]{BB}) applies. This is the only specialized geometric theorem used.

\subsection{The two-dimensional calculation}
With the coefficient of a path given by \(z^\chi\), put
\[
 P(z)=1+z+\cdots+z^{r-1},\qquad x(z)=2+L^2P(z)P(z^{-1}).
\]
For nontrivial characters with \(P(z)P(z^{-1})\ne0\), the two lifted cores give a basis of twisted first homology over a field. Indeed \(H_0,H_2\) vanish (coinvariants and invariant sections), and the Euler characteristic gives dimension two. Pairing with the inverse character gives the two off-diagonal intersection entries \(P(z),-P(z^{-1})\), up to the convention for inversion. Along \(a\) the heights are zero and along \(b\) they are \(n_i\), each occurring once. The self-intersections are zero by parallel displacement. These computations also hold over a local coefficient ring when the same conditions hold in the residue field. The extreme differentials then split by unit minors, and the intersection determinant is a unit.
\par On this basis each twist adds \(L\) times the relevant intersection sum to one coordinate. This follows by lifting the transverse arcs in the defining strips. The two additions have the same positive sign at the ordinary character. Up to choice of the generator of the cyclic deck group the product is
\[
 G(z)=
 \begin{pmatrix}1&LP(z)\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\ LP(z^{-1})&1\end{pmatrix},\qquad
 \det G=1,\quad \operatorname{tr} G=x(z).                         \tag{1}
\]
The chosen lifts fix the points over the marked crossing, so no extra deck translation occurs. We use (1) over a formal field and over finite cyclic covers. For a connected surface bundle with monodromy \(U\), abelianizing its semidirect product gives
\[
 H_1(\text{bundle};\Z)\simeq \Z\oplus\cok(U_*-1:H_1(\text{fiber};\Z)\to H_1(\text{fiber};\Z)).
 \tag{2}
\]

\section{A slope of the monodromy on deeper covers}
Fix a prime \(p\ge7\) not dividing \(d L r (r^2-1)(4+L^2r^2)\). Take any faithful \(\rho:\GG\to\GL_b(\Z_p)\). Section~5 provides such representations. Set \(F_0=F\cap\ker(\rho\bmod p)\), and let \(S_0\) be the corresponding surface. Choose \(m\ge1\) such that
\begin{itemize}
\item \(\rho(t^m)\equiv1\bmod p\) and the based lift of \(\psi^m\) acts trivially on \(H_1(S_0;\F_p)\),
\item \(m\) is divisible by the orders of the two roots of \(Y^2-x(1)Y+1\) over \(\overline{\F}_p\).
\end{itemize}
All these conditions are finite. Write \(a_*=v_p(m)\) and \(R=2p^{a_*}\). Throughout this part the character on \(F_0\) is the restriction of \(\chi\), without division by its content.

\begin{lem}\label{slope}
On \(H_1(S_0;\F_p((X))_{(1+X)^\chi})\) the lift of \(\psi^m\) minus the identity has at least two eigenvalues, counted with multiplicity, of \(X\)-valuation \(R\).
\end{lem}
\begin{proof}
On \(S\), the first nonconstant term of \(x(1+X)\) is
\[
       L^2 r^2(r^2-1)X^2/12 .
\]
This follows by summing the quadratic coefficients of \((1+X)^{i-j}\). The two roots at zero are distinct. Solving recursively for the two eigenvalues of (1) shows that each differs from its constant term first in degree two. Taking the \(dm\)-th power sends each constant term to one and multiplies the first order of deviation from one by \(p^{a_*}\), by Frobenius. To pass to \(S_0\), take the dual cohomology with inverse coefficients. Restriction is injective. A cocycle whose restriction is a coboundary may be adjusted to vanish on the normal subgroup \(F_0\). Its values then lie in the \(F_0\)-invariants, which vanish since \(\chi(F_0)\ne0\). Here degree-one cohomology is represented by crossed homomorphisms, as follows by evaluating a cocycle on based loops and using concatenation. The maps commute with the based lifts. Dualizing yields the required eigenvalues upstairs.
\end{proof}

\subsection{The auxiliary groups}
Let \(P_n=\rho(F_0)\bmod p^n\), a finite \(p\)-group, and let \(I_n\) denote its augmentation ideal over \(\F_p\).
\begin{lem}\label{aug}
\(I_n^{\,1+b^2(p^{n-1}-1)}=0\). Conjugation by \(\rho(t^m)\) acts trivially on each \(I_n^j/I_n^{j+1}\).
\end{lem}
\begin{proof}
For \(U_j=P_n\cap(1+p^j M_b)\), assign \(u-1\) weight \(p^{j-1}\) when \(u\in U_j,\ j\ge1\). Filter by the spans of products of total weight at least the indicated bound. The filtration terminates. Indeed the ordinary augmentation ideal is nilpotent by induction after quotienting by a central group of order \(p\), whose central augmentation generator has \(p\)-th power zero, and the possible nonzero weights are bounded.
\par Choose at most \(b^2\) lifts of a basis per \(U_j/U_{j+1}\). Their symbols generate the graded algebra by expanding products of lifts. Commutators of group elements lie in \(U_{j+k}\), so their error has weight at least \(p^{j+k-1}>p^{j-1}+p^{k-1}\). Thus symbols commute. A \(p\)-th power is a linear combination of next-layer symbols, by \( (u-1)^p=u^p-1\). Reduction from low to high layers leaves exponents below \(p\), of total weight at most \((p-1)b^2\sum_{j=1}^{n-1}p^{j-1}\). Ordinary powers are contained in the respective filtration steps. Finally \(I_n/I_n^2\) is spanned by the images of \(F_0\) under \(u\mapsto u-1\), which factors through mod-\(p\) abelianization. The graded algebra for ordinary powers is generated in degree one.
\end{proof}

\section{Retention of an exact Smith layer}\label{retention}
Fix a large constant \(C\) to be chosen. Write \(k=n+C,\ N=p^k,\ e=(p-1)p^{k-1},\ l=p^{k-1}\). Let \(\zeta\) be a primitive \(N\)-th root of unity, \(K=\Q_p(\zeta)\), \(\pi=\zeta-1\), and \(\OO=\Z_p[\zeta]\). Use \(w(\pi)=1\), so \(w(p)=e\). Indeed \(\Phi_N(1+X)\) is Eisenstein, with reduction \(X^e\) and constant \(p\). The powers of \(\pi\) of degree below \(e\) have distinct valuations modulo \(e\), giving the asserted integer ring.
\par Use the full regular system on \(S_0\) with labels \(P_n\times\Z/N\) via \((\rho,\chi)\). The associated cover may be disconnected. Let \(\Lambda\) be its first homology over \(\Z_p\), free because each component is an oriented surface. Denote by \(T\) the lift of \(\psi^m\) acting on labels by conjugation on \(P_n\) and the identity on the cyclic coordinate. The primitive rational summand of \(\Lambda\otimes\Q_p\) identifies by evaluation at \(\zeta\) with the \(K\)-homology of the \(P_n\)-system twisted by \(\zeta^\chi\).

\begin{prop}[Lattice control]\label{lattice}
For any \(\epsilon>0\), one can fix \(C\) sufficiently large that, for all large \(n\), there is a \(T\)-equivariant rational projection \(E\) onto a \(K\)-subspace \(W_K\) in this primitive summand and a full \(\OO\)-lattice \(W\) in it with
\[
 \rk_{\OO}W\ge2|P_n|,\qquad (T-1)W=\pi^R W,\qquad
 \pi^{l+h_n} W\ \subset\ \Lambda,\qquad E(\Lambda)\ \subset\ \pi^{-h_n}W,       \tag{3}
\]
where \(0\le h_n\le\epsilon e\) is integral. The first inclusion regards \(W_K\) as a subspace of the full rational homology.
\end{prop}
\begin{proof}
We give the details of uniformity in the matrix size. A map has loss at most \(c\) if all entries have \(w\ge-c\). A bounded loss below is independent of \(n,C\) and of the number of repeated blocks. Products add losses and sums take their maximum.

\leg{Fixed surface complex}
Take a finite based cellular model of \(S_0\) and a based cellular representative of the lift. With only the cyclic variable, differentials and the chain map are matrices over \(\Z_p[z^{\pm1}]\). Over \(\F_p((X))\), \(z=1+X\), the outer homologies vanish. Choose a square pivot for the surjective first differential, solve for those coordinates in a cycle, and choose a full column rank pivot for the second differential in the remaining coordinates. Subtract boundaries to set the latter pivot coordinates to zero. This represents homology by a coordinate space. The maps taking a cycle to its coordinates and taking coordinates to a cycle are rational expressions in the differentials using just these two inverses.
\par The pivots remain invertible at \(\zeta\) with bounded loss. For an integral Laurent polynomial with nonzero reduction of order \(j\) at \(1\), its value has \(w=j\) once \(e>j\), by expansion at \(1\). This applies to the determinants. In these coordinates call the matrix of \(T-1\) at \(\zeta\), without \(P_n\), \(A_0\). Its entries have bounded loss. Its characteristic polynomial has integral coefficients in \(\OO\), since \(T\) acts on the torsion-free quotient of integral twisted homology. At least two roots have valuation \(R\). To see this, evaluate its coefficients as the above rational functions. Coefficients with nonzero reduction have the same valuation as in the formal computation, while those reducing to zero have valuation at least \(e-O(1)\). For a monic polynomial \(\sum c_jY^j\) the piecewise linear function
\[
       y\longmapsto\min_j\{w(c_j)+jy\}
       =\sum_{\lambda}\min\{y,w(\lambda)\}
\]
detects root multiplicity by the drop of slope. The identity follows by multiplying linear factors, using the least minimizing index in a product to exclude cancellation. Near \(R\) the function is thus unchanged from Lemma~\ref{slope} for \(e\) large.

\leg{The increasing number of blocks}
Use a basis of \(\F_p[P_n]\) adapted to the powers of \(I_n\), lifted to a unimodular \(\Z_p\)-basis. On degree \(j\) multiply the coordinates by \(\pi^{Aj}\), where \(A\) is a fixed large positive integer. Before rescaling, modulo \(p\) all matrices are triangular by the filtration, with diagonal copies of the corresponding fixed surface matrices. Indeed translations act trivially on the graded pieces and Lemma~\ref{aug} applies to the extra permutation of the chain map. This statement holds coefficient by coefficient in \(z\).
\par Put \(J=b^2(p^{n-1}-1)\). After rescaling, every matrix differs from the direct sum of the fixed matrices by entries of valuation at least \(\min(A,e-AJ)\). Terms increasing the filtration gain at least \(A\), while all other errors are divisible by \(p\) before rescaling. Choose \(C\) so \(AJ\) is a sufficiently small fraction of \(e\). In particular the minimum is \(A\) for large \(n\). The same elimination of pivots gives a matrix for \(T-1\) differing from \(A_0^{\oplus |P_n|}\) by entries of valuation at least \(A-O(1)\). Indeed for a repeated pivot \(D\), the inverse of \(D+\Delta\) is given by the series for \((1+D^{-1}\Delta)^{-1}D^{-1}\). Only a fixed number of inverses and products are used. Both the cycle representatives and coordinate maps have bounded loss in the rescaled bases.

\leg{An invariant lattice for the chosen valuation}
In a single fixed-size block split \(A_0\) by the two monic factors for roots of valuation \(R\) and for the other roots, defined over \(K\) by Galois invariance. These factors are integral and their resultant has valuation at most \(b_0^2 R\), where \(b_0\) is the fixed block size. Indeed cross differences have valuation the lesser root valuation. If the complement is empty, no splitting is needed. Otherwise the B\'ezout projectors have bounded loss by the adjugate of the Sylvester matrix and the bounded loss of \(A_0\). Use bases for the intersections of the two spaces with the coordinate lattice. This change and its inverse have bounded loss, since the projections do and each intersection is saturated. On the selected space enlarge its intersection lattice \(W_0\) to
\[
               \sum_{j=0}^{b_0-1}(\pi^{-R}A_0)^j W_0.
\]
This costs bounded loss. The normalized operator is an automorphism there by its integral characteristic polynomial with unit constant term and Cayley--Hamilton.

\par In the repeated new bases the operator has the form \(D+\Delta\), with \(D\) the direct sum of the unperturbed selected and complementary blocks, and \(w(\Delta)\ge A-O(1)\) entrywise. On matrices off the two diagonal parts the operator \(X\mapsto DX-XD\) has inverse of bounded loss, say \(c\). It works separately on pairs of fixed-size blocks. Each determinant is the cross resultant up to sign, by triangularizing over a splitting field, and its cofactors have bounded loss.
\par For clarity, if the current error is \(\Delta'\), solve
\[
 DX-XD=-\Delta'_{\rm off},\qquad X_{\rm diag}=0 .
\]
Writing \(\nu=w(\Delta'_{\rm off})\) for the minimum entry valuation, one has \(w(X)\ge\nu-c\). Conjugation by \(1+X\) leaves error \((1+X)^{-1}(\Delta'_{\rm diag}+\Delta' X)\). If the original error bound is \(b'>c+1\), all errors remain of valuation at least \(b'\), and the off-diagonal valuation rises by at least \(b'-c\). The product of the changes converges with integral inverse. Take \(A\) large enough also to give \(b'>R\). On the resulting selected lattice \(W\), the operator divided by \(\pi^R\) is still invertible modulo \(\pi\). Its rank before division is at least \(2|P_n|\). Project along the complementary part and set the projection to zero on the other cyclic conductors.

\leg{Return to the integral cover}
A cycle integral in the full group ring evaluates integrally in \(\OO\). In either direction between the selected coordinates and the specialized chain complex the loss is at most \(AJ+O(1)\), including the one change of weights. Thus \(E(\Lambda)\subset\pi^{-h_n}W\) and \(\pi^{h_n}W\) has integral specialized cycle representatives, with \(h_n\le\epsilon e\) by first fixing \(A\) and then \(C\). To return such a cycle to the full cover use the module map
\[
 \OO=\Z_p[z]/\Phi_N(z)\ \longrightarrow\ \Z_p[z]/(z^N-1),
 \qquad u\longmapsto (z^l-1)\widetilde u .
\]
It is well defined by the factorization of \(z^N-1\), vanishes at lower conductors, commutes with the differentials and evaluates to multiplication by \(\zeta^l-1\), of valuation \(l\). This proves the other inclusion in (3).
\end{proof}

\begin{lem}[Counting one exact order]\label{smith}
Under (3), set \(b_s=k-1-a_*+s\) and \(B_s=T^{p^{b_s}}-1\) for \(s\ge1\). Then
\[
 \mult_{\Z/p^s}\Tor\cok(B_s\mid\Lambda)
 \ \ge\ (\rk_{\OO}W)\,(e-3l-2h_n).
 \tag{4}
\]
\end{lem}
\begin{proof}
If \(U-1=\pi^u V\) on \(W\), with \(V\) invertible over \(\OO\), then \(U^p-1\) is a unit matrix times \(\pi^{\min(pu,e+u)}\) provided \(u\ne l\). This is the unique lowest term of the binomial expansion. Starting at \(2p^{a_*}\), after \(k-1-a_*\) steps one reaches \(2l\) without a tie. Thus \(B_s W=\pi^{se+2l}W\).
\par Smith reduction over \(\Z_p\) identifies the count in (4) with the dimension over \(\F_p\) of the image of \(B_s\Lambda\cap p^s\Lambda\) modulo \(p^{s+1}\Lambda+B_s(p\Lambda)\). In one diagonal coordinate precisely exponent \(s\) contributes. For \(w_0\in\pi^{l+h_n}W\), one has \(w_0\in\Lambda\) and \(B_s w_0\in p^s\Lambda\). If its class vanishes, project the resulting equality by \(E\) and invert \(B_s\) on \(W_K\). This gives
\[
 w_0\in \pi^{e-2l-h_n}W+\pi^{e-h_n}W=\pi^{e-2l-h_n}W .
\]
Counting the intervening residue layers proves (4), since \(\OO/\pi=\F_p\).
\end{proof}

\section{Faithfulness, congruence depth and degree}\label{faith}
Choose \(\epsilon\) with \(1-3/(p-1)-2\epsilon>0\). Fix \(C\) as in Proposition~\ref{lattice}, increasing it so \(C>a_*+1\). Put
\[
 K_n=F_0\cap\ker(\rho\bmod p^n)\cap\ker(\chi\bmod p^{n+C}),
 \qquad \GG_{n,s}=K_n\rtimes\la t^{m p^{b_s}}\ra .
\]
Here \(K_n\) is normal in \(\GG\) and \(\rho(t^{m p^{b_s}})\equiv1\bmod p^n\) by the binomial expansion. In fact \(\GG_{n,s}\) is precisely the intersection in \(\GG\) of the three congruence conditions for \(\rho,\chi,\eta\) at moduli \(p^n,p^{n+C},m p^{b_s}\), respectively.
\par These are standard levels of a single faithful representation for each \(s\). On the finite-index normal subgroup
\[
 \Delta_s=\{\chi\in p^C\Z,\quad \eta\in m p^{C-1-a_*+s}\Z\}\subset\GG
\]
take the direct sum of \(\rho\) with the two unipotent \(2\)-by-\(2\) representations whose upper entries are \(\chi/p^C\) and \(\eta/(m p^{C-1-a_*+s})\). Induce to \(\GG\) using the finite coset set. An element in the level kernel must fix the cosets, since a nontrivial block permutation cannot reduce to the identity. Within \(\Delta_s\) the kernel is the intersection of conjugates of \(\GG_{n,s}\), which equals \(\GG_{n,s}\) by normality. The induced map is faithful.

\leg{Components and counting}
Put \(E_n=[F_0:K_n]\). The disconnected regular system used above has \(c_n=|P_n|N/E_n\) components. The power \(T^{p^{b_s}}\) acts trivially on labels over the basepoint and commutes with label translations. Thus it fixes the components and gives identical homology operators on them. On the identity component its mapping torus is the cover for \(\GG_{n,s}\). Dividing (4) by \(c_n\), using (2) and \(e/N=1-1/p\), gives
\[
 c E_n\le m_{p,s}(M_{n,s})\le b_{\F_p}(M_{n,s})
 \le 3+(2g(S_0)-2)E_n,\quad c=2(1-1/p)(1-3/(p-1)-2\epsilon)>0 .
 \tag{5}
\]
The upper bound follows from the genus of the connected fiber. All constants are independent of \(s\).

\leg{The extra time steps}
A one-vertex surface presentation for \(S_0\) has one-cells giving a basis of ordinary \(H_1\) modulo \(p\). On the regular system, \(T-1\) raises the augmentation filtration on one-chains modulo \(p\) by at least one. Indeed the augmentation matrix is the identity for \(T\), and its label automorphism acts trivially on each graded piece by Lemma~\ref{aug} and the fixed cyclic label. The product ideal has nilpotence index at most \(N+J\), by expanding a power of the sum of the two ideals. Thus \(T^{p^{b_s}}\) acts trivially on mod-\(p\) homology for \(s\ge a_*+2\) and \(C\) sufficiently large. The integral homology is free and reduces onto mod-\(p\) homology, so \(B_s\equiv0\bmod p\) on it. For odd \(p\),
\[
 B_{s+1}=pB_s\left(1+\sum_{i=2}^{p}\frac{\binom pi}{p}B_s^{i-1}\right),
\]
where the last factor is integral and congruent to the identity modulo \(p\). This proves the uniform shift and the constancy of free rank. In this range the last inequality of (5) is an equality.

\leg{Growth of congruence indices}
On the fixed finite-index group \(F_0\cap\ker(\chi\bmod p^C)\) combine \(\rho\) and the unipotent character \(\chi/p^C\). Its kernels at level \(n\) are \(K_n\). For any integral matrix group and odd \(p\), the successive layers embed in the fixed matrix space modulo \(p\) by \(1+p^n X\mapsto X\bmod p\). Their images are nested increasingly by taking \(p\)-th powers. Hence their dimensions stabilize at some \(h\) and \(E_n=c' p^{hn}\) eventually. The character shows \(h\ge1\). As
\[
             D_{n,s}=[F:F_0] E_n\,m p^{n+C-1-a_*+s},
\]
this proves the asserted form of the estimates once \(\rho\) is available.

\subsection{Integral holonomy and infinitely many dimension-five towers}
We give details to avoid any arithmeticity or strong approximation assumption. The closed hyperbolic structure identifies \(\GG\) with a cocompact torsion-free group of orientation-preserving isometries of hyperbolic space, hence with a subgroup of \(\mathrm{PSL}_2(\C)\). Use its faithful adjoint representation on \(\mathfrak{sl}_2\), preserving the nondegenerate trace form. The entries of generators and inverses generate a finitely generated field of characteristic zero. Write it as a finite simple extension of \(\Q(\mathbf x)\) for an algebraically independent tuple \(\mathbf x\). After inverting one nonzero integral polynomial in \(\mathbf x\), the primitive element satisfies a monic equation with invertible discriminant, and every entry is a polynomial in that element over the localized ring. Additional finitely many nonzero elements and their inverses can be included.
\par For all large \(p\) choose algebraically independent values in \(\Z_p\) at which the inverted polynomial is a unit. A nonzero reduction of degree below \(p\) in each variable cannot vanish everywhere, and each residue ball is uncountable whereas algebraic closures of finitely generated fields are countable. A root of the monic equation gives an embedding into a finite extension of \(\Q_p\) with integral matrices and inverses. Restriction of scalars on the lattice of integers gives the required \(\rho\). Equivalently one can use the free \(\Z_p\)-lattice generated by the powers of the integral root up to its local minimal degree.
\par For infinitely many primes one can take the root in \(\Z_p\). First specialize \(\mathbf x\) to integers away from the inverted polynomial. The resulting separable monic polynomial, after clearing denominators, has a simple root modulo infinitely many primes. Indeed a nonconstant integral polynomial \(Q\) has infinitely many prime divisors of its nonzero values. If they all divided \(B\), take \(Q(u)\ne0\) and consider \(Q(u+BQ(u)y)/Q(u)\), an unbounded integer polynomial congruent to \(1\bmod B\). Excluding the finitely many bad primes gives simplicity. Lift the specialized residue tuple to algebraically independent values as before. The simple root lifts by solving one linear equation at each successive digit. This proves the assertion, also covering the rational function field case directly.

\leg{Dimension at these places}
The action of \(F\) on \(\mathfrak{sl}_2(\C)\) spans the full endomorphism algebra. Here are details. Diagonalize a nonidentity loxodromic \(u\in F\) with fixed points \(0,\infty\). Nonidentity elements are loxodromic since the quotient is closed and the action free. Choose a noncommuting \(v\in F\). Sharing exactly one fixed point would make \(\la u,v\ra\) triangular with a nontrivial unipotent commutator, impossible. Fixing both individually would give commutation. Both fixed points of \(v\) are therefore finite and nonzero. A high power of \(v\), written \(\left(\begin{smallmatrix}a&b\\c&d'\end{smallmatrix}\right)\), has all four entries and \(ad'+bc\) nonzero. Indeed after rescaling the powers converge to a rank-one matrix with image and kernel the two eigenlines, hence all four entries nonzero, and for that limit \(ad'=bc\ne0\). Its adjoint has no zero entry in the usual root and diagonal basis. The three spectral projections of \(\Ad u\) are polynomials in it, so multiplying on the two sides of this adjoint gives all matrix units.
\par Include the determinant of nine independent such group matrices (as vectors) and its inverse in the localization. At the degree-one choices above the reduced action thus remains absolutely irreducible. The three-dimensional infinitesimal orthogonal space of the trace form has the same action via \(X\mapsto [X,-]\), an injection and hence an isomorphism for all large \(p\). Congruence layers for the combined fiber group are \(F\)-invariant subspaces of this three-space plus the trivial character line. A nonidentity commutator in \(F_0\) gives a nonzero first component with zero character at some depth, hence at all larger depths by powering. Irreducibility gives the full three-space. An element with nonzero character in the combined group has a power in the first congruence subgroup. For its successive \(p\)-powers the character can initially be deeper than the matrix.
\par To separate the coordinates, write \(J_n'\) for the image under \(\rho\) of the character-zero subgroup of \(F_0\) at depths at least \(n\). The preceding commutator argument shows \(J_n'\) maps onto the entire infinitesimal orthogonal space for all large \(n\). Consequently any isometry of the trace form congruent to the identity at such a depth can be matched modulo any higher power by a character-zero element, successively correcting one digit. Take a power of the element with nonzero character so its matrix lies at this depth and its scaled character has valuation \(j\) at least this depth. Cancel the matrix modulo \(p^{j+1}\) by a character-zero element. This supplies the pure character line in layer \(j\) and thereafter. Thus \(h=4\). The same successive approximation gives a neighborhood in the orthogonal group and in the additive line independently. The former has dimension three by the chart \(X\mapsto(1-X)(1+X)^{-1}\) for skew operators near zero. The time generator provides a further independent line since its high powers approach the identity in the orthogonal coordinate, which the fiber closure can cancel. Induction adds only a finite coset action and conjugate blocks determined by the first block on \(\Delta_s\), since \(\chi,\eta\) are invariant under conjugation. This proves analytic dimension five and completes Theorem~\ref{A}.

\subsection{A criterion independent of the two-twist model}
\begin{cor}\label{general}
Let a based orientation-preserving surface automorphism of a closed surface of genus at least two preserve a nonzero integral character \(\chi\). Suppose its mapping-torus group embeds in \(\GL_b(\Z_p)\), \(p\ge5\). On the twisted first homology with weight \((1+X)^\chi\) over \(\F_p((X))\), assume that for some positive power of this based automorphism, its action minus identity has an eigenvalue of valuation
\[
          j p^a,\qquad a\in\Z,\qquad 2\le j\le p-3,\quad j\in\Z.
\]
Then the standard faithful towers with the estimates of Theorem~\ref{A} exist at this \(p\), with exponents \(h+1,h\) given by the combined fiber congruence indices. Hyperbolicity is not required.
\end{cor}
\begin{proof}
Choose the time power \(m\) divisible by the given power, killing the two finite actions in the first bullet of Section~3. After multiplying further by a power of \(p\) the valuation becomes \(j p^{a_*}\) with \(a_*\ge0\), by the binomial formula in characteristic \(p\). Use this \(a_*\) in the time depth, irrespective of \(v_p(m)\). The restriction argument of Lemma~\ref{slope} preserves at least one such eigenvalue. In Proposition~\ref{lattice} take \(R=j p^{a_*}\) and replace \(2|P_n|\) by \(|P_n|\). The binomial step now reaches \(jl\), since \(1<j<p\), and (4) has \(e-(j+1)l-2h_n\) in place of \(e-3l-2h_n\). This is positive for small fixed \(\epsilon\). The construction up to Section~5.1 applies unchanged.
\end{proof}

\section{Uniform control outside the selected primes}\label{bound}
We now take \(r=2q\), \(L\ge2\) prime to \(q\), and \(d>1\) coprime to \(qL\), for instance the least prime not dividing \(qL\). Put \(M=M(r,L,d)\). Fix a normal subgroup \(U\) of \(q\)-power index in \(\GG\), let \(P=\GG/U,\ u=|P|\). In this part \(z\) is a Laurent variable and \(P\) without argument denotes the quotient group. Use the regular coefficient system of \(P\) on the mapping torus, with a path additionally weighted by \(z^\chi\). On the surface, over any field \(\mathbf k(z)\), the outer homologies vanish. Indeed an element of value one acts as \(z\) times a permutation, with no invariants or coinvariants. Top cycles are invariant sections, as is seen by propagating face coefficients across adjacent edges. Thus the surface \(H_1\) has dimension \(2u\). Let \(A\) be its monodromy, including the label permutation from the time direction.

\begin{prop}[Extreme coefficient]\label{edge}
Over \(\Q(z)\), \(\mathcal D_U(z)=\det(1-A)\) is an integral Laurent polynomial with top degree \(du(r-1)\). Its top coefficient has absolute value
\[
       L^{\,u\sum_{j=1}^{2d}1/o_U(g_j)},                           \tag{6}
\]
where \(o_U(g_j)\) denotes order in \(P\), and the \(g_j\) are fixed nontrivial elements of \(F\) independent of \(U\). The same polynomial reduces to the homological determinant over any field. In particular it is nonzero in every characteristic not dividing \(L\).
\end{prop}
\begin{proof}
Use the graph and face model of Section~\ref{surface}. Computations for a single twist are maps from its pullback system to the system on its target. In a composition the intermediate systems are pulled back by the suffix of maps still to be applied, so every loop acts on labels by a regular permutation from \(P\). This does not require each twist to preserve \(U\). Trivialize at vertices along horizontal paths. All intermediate edge weights are unchanged in the \(z\)-coordinate. The final identification from the time letter acts by permutations at the vertices with height zero. Equivalently use the mapping-torus presentation with one vertical edge at each crossing, all assigned weight zero. The edge relations permit these weights because the twists preserve the edge cochain.
\par On one-chains use \(a_i\) and \(z^{n_i}b_i\) as bases for each set of labels. In the two triangular substitutions the off-diagonal blocks have the forms
\[
   H:\ b_i\to a_j\ \text{ with block }\ z^{n_i}C_{ji},\qquad
   V:\ a_i\to b_j\ \text{ with block }\ z^{-n_i}D_{ji}.
\]
Here the arrows refer to the rescaled bases. For example the path \(B_i\) reaches the beginning of \(b_j\) at height \(n_j-n_i\). Each indicated block, up to left and right permutations, is \(1+Q+\cdots+Q^{L-1}\) for the permutation \(Q\) of the full core based at \(i\). The diagonal blocks of the triangular maps are permutations. On a cycle of length \(o\), with \((o,L)=1\), the indicated sum has determinant \(L\), since power \(L\) permutes the nontrivial \(o\)-th roots. There are \(u/o\) cycles. For inverse substitutions one instead uses negative turns, changing only signs and permutations in this determinant calculation.

\par The constant nature of the maps on zero- and two-chains deserves attention. On each segment \(W_i\) the two substitutions give \(A_i^LW_i A_{wi}^{-L}\) and \(B_i^LW_i B_{wi}^{-L}\) after cancellation. This uses \(a_i A_{hi}=A_i a_i\) and the vertical counterpart. Around a face the conjugating paths telescope. Extend across a disk by that disk with the indicated whisker and the cancellation homotopies in the graph. The whisker has zero height. This cellular map induces the desired map on first homology, which already depends only on the action on paths. Thus on zero- and two-chains we get constant permutation matrices.
\par Let \(A_1\) be the total operator on one-chains, and \(D_0=d(r-1)\). Each entry has degree at most \(D_0\). A term at this degree must use the off-diagonal \(H\) at the unique index with \(n_i=r-1\) in every pair. Since \(V\) precedes it and all other transitions have nonpositive or zero weight apart from \(H\), one must also check paths starting in the vertical family. In the first pair they can remain vertical through \(V\) at zero cost. After the first \(H\) every such path is horizontal. In the remaining pairs the only permitted horizontal input is \(a_0\), and it must switch by \(V\) to that unique highest vertical index. 
\par More explicitly, the coefficient of degree \(r-1\) in a single pair factors through the \(u\)-space of that highest vertical index, with output only horizontal. Its restriction from \(a_0\) and projection back to \(a_0\) is the product of the two extreme blocks, which is invertible over \(\Q\). In the full product the top matrix \(J_1\) still has rank \(u\), its output is horizontal, and on horizontal inputs it is supported only at \(a_0\). Its principal \(a_0\)-block has determinant of absolute value (6), using precisely the core in each extreme block, pulled along the remaining twists. These are images of cores by automorphisms up to conjugacy, hence nontrivial. A principal \(u\)-minor involving a vertical row vanishes, and one using other horizontal columns vanishes as well.
\par The coefficient of \(y^i\) in \(\det(1-yA_1)\) has degree at most \(iD_0\), with equality and the stated absolute leading coefficient for \(i=u\). Passing to \(H_1\) divides this polynomial by the two constant-in-\(z\) determinants on zero- and two-chains, by the two boundary exact sequences. Division as a power series in \(y\) gives integral Laurent coefficients and commutes with reduction. The same degree bounds up to \(u\) hold, with the top coefficient unchanged at \(u\). For \(i>u\), use the complementary coefficient of \(A^{-1}\) of index \(2u-i\). The determinant of \(A\) is a constant sign, by triangularity on one-chains and the two constant permutations. Each inverse twist pair still has maximum degree at most \(r-1\). This gives degree at most \((2u-i)D_0<uD_0\). Evaluating at \(y=1\) proves the claim.
\end{proof}

\subsection{Consequences for the cyclic direction}
Write \(N=q^k\) and \(Y(U,k)\) for the connected cover corresponding to \(U\cap\ker(\chi\bmod N)\). The full regular system with labels \(P\times\Z/N\) gives \(\widehat Y(U,k)\), a union of \(c\) isomorphic copies of \(Y(U,k)\) with \(1\le c\le u\). Its total degree is \(uN\). For the connected degree \(D\) this gives \(N\le D=uN/c\le uN\).
\begin{lem}\label{good}
For fixed \(U\) there is a constant \(C_U\) such that \(b_{\mathbf k}(Y(U,k))\le C_U\) for every \(k\) and every characteristic zero or prime to \(L\). Moreover
\[
\begin{split}
 \log|T(Y(U,k))[q^\infty]|&=O_U(k+1),\\
 \lim_{k\to\infty}\frac{\log |T(Y(U,k))[\ell^\infty]|}{D}
 &\le (\log\ell)v_\ell(L)\sum_{j=1}^{2d}1/o_U(g_j)
 \qquad (\ell\ne q).
\end{split}                                                       \tag{7}
\]
For fixed \(\ell\nmid qL\) the numerator in the second line is bounded as \(k\) varies.
\end{lem}
\begin{proof}
Over \(\mathbf k(z)\) in the indicated characteristics the mapping-torus complex is acyclic. Cutting at the fiber gives the cone of \(1-\)monodromy on the surface chains, by taking the prisms of the cells. Proposition~\ref{edge} and the vanishing of the two outer surface groups give the assertion. The integral Laurent matrices for the mapping torus have bounded support for fixed \(U\). Write \(c_i\) for their chain ranks. There are nonzero minors of sizes \(c_0\) in \(\partial_1\) and \(c_1-c_0\) in \(\partial_2\). After imposing \(z^N=1\), a square minor \(F(z)\ne0\) of size \(a\) gives rank at least \(aN-\operatorname{breadth}(F)\). To see this, diagonalize over the Laurent PID and sum the degrees of the gcds with \(z^N-1\). This also treats multiple roots. Adding the two losses bounds \(b_{\mathbf k}(\widehat Y(U,k))\) uniformly by support alone.
\par For \(\ell\ne q\), the cyclic algebra over \(\Z_\ell\) splits by conductors, since \(N\) is a unit. After a finite unramified extension it splits into characters with distinct reductions. This follows by lifting the simple roots over a finite residue field one digit at a time. For all high conductors the surface \(H_0,H_2\) vanish even on reduction since \(z\) has order larger than the permutation order for a value-one loop. Thus the integral surface \(H_1\) is free by split pivots. The valuation of its specialized determinant is exactly the minimum valuation \(\mu_\ell\) of the coefficients of \(\mathcal D_U\), except at finitely many characters. Indeed after dividing by \(\ell^{\mu_\ell}\) the reduction has finitely many nonzero roots. The cone then gives length \(\mu_\ell\) for each such character, by Smith reduction. Length over the extended integer ring agrees with the original length under unramified scalar extension, with the characters counted individually. Lower conductors stabilize as direct factors. Thus the total length on \(\widehat Y(U,k)\) is \(N\mu_\ell+O_{U,\ell}(1)\). Divide by \(uN\) and apply (6).
\par For \(q\), fix lifts of the two minors nonzero modulo \(q\), writing \(F\) for the second. At a primitive \(q^j\)-th root \(\xi\) for large \(j\), the two minors are nonzero, and
\[
 v_q(F(\xi))=\ord_{z=1}(\overline F)/\varphi(q^j)
\]
by the same Eisenstein calculation as in Section~\ref{retention}. Take \(N_0=q^{j_0}\) past all exceptions. In \(R_N=\Z_q[z]/(z^N-1)\), the kernel of reduction to \(R_{N_0}\) is isomorphic by multiplication by \(z^{N_0}-1\) to \(\Z_q[z]/((z^N-1)/(z^{N_0}-1))\). On the complex over this high part the first homology is finite by the two ranks in characteristic zero. Its length is bounded by the valuation of the determinant of the chosen second square submatrix acting on the high part. Indeed \(H_1\) is the torsion in the cokernel of \(\partial_2\) there, and the determinant is a full rank minor over \(\Z_q\). This valuation is the sum over high roots, hence \(O_U(k+1)\). In the long exact homology sequence the torsion in the middle maps into the fixed low torsion with kernel bounded by the high group. This proves (7).
\end{proof}

\section{A fixed order and a large order at the same level}
Take the cyclic cover \(X_k=Y(\GG,k)\) with \(N=q^k\). Its connected fiber is the \(\chi\bmod N\) cover. Set
\[
 D_0(X)=2,\quad D_1(X)=X,\quad D_{j+1}(X)=X D_j(X)-D_{j-1}(X),
 \quad \mathcal F(z)=D_d(x(z))-2 .
\]
Here \(D_j(X)\) denotes a trace polynomial only in this section. The top and bottom Laurent coefficients of \(\mathcal F\) are \(L^{2d}\), at degrees \(\pm d(r-1)\). Write \(b=2d(r-1)\).
\begin{prop}\label{large}
There is a constant \(\delta>0\) such that for all large \(k\), \(T(X_k)\) has a direct factor
\[
     (\Z/L)^{2\varphi(N)}\ \oplus\ \Z/B(k),\qquad
     \log B(k)\ge\delta N,\qquad (B(k),qL)=1 .
\]
Each prime \(\ell\mid B(k)\) satisfies \(\ell\ge N^{1/b}\), and for \(q=2,3\) it satisfies \(\ell\ge\delta N\) after decreasing \(\delta\).
\end{prop}
\begin{proof}
For \(k>v_q(r)\) consider the integer
\[
       \mathcal R_k=\prod_{\zeta\ {\rm primitive\ of\ order}\ N}\mathcal F(\zeta).
\]
It is a positive integer by Galois invariance, integrality and \(P(\zeta)\ne0\). For each \(\ell\ne q\) take the direct summand of the integral \(\ell\)-adic cyclic algebra of exact conductor \(N\). Its \(H_1\) in the surface has rank two per character and (1) is valid integrally after unramified splitting. Indeed reduced primitive characters still have order \(N\), so neither \(P(\zeta)\) nor its inverse-character counterpart vanishes. Formula (2) gives torsion length \(v_\ell(\mathcal R_k)\) on this summand since \(\det(1-G^d)=-\mathcal F\).
\par If \(\ell\mid L\), then \((G-1)/L\) is invertible on it by (1), and \(1+\cdots+G^{d-1}\equiv d\) is invertible. This gives exactly \(2\varphi(N)\) factors of order \(\ell^{v_\ell(L)}\) there. This descends from the unramified splitting since Smith multiplicities are unchanged by it. At \(q\), the value \(v_q(\mathcal R_k)\) is bounded by the expansion at \(1\), since \(\overline{\mathcal F}\ne0\). More precisely it eventually equals \(\ord_1(\overline{\mathcal F})\).
\par For \(x=2+y,\ y>0\), one has \(D_d(x)-2\ge d^2 y\). Write \(x=2\cosh u\) and use \(\sinh(du/2)\ge d\sinh(u/2)\). Since the nonzero product of the \(P(\zeta)\) is an integer, it follows that
\[
 \mathcal R_k\ge (Ld)^{2\varphi(N)}.
\]
Removing all prime powers at \(qL\) leaves an integer with log at least \(2\varphi(N)\log d-O(1)\).
\par At every remaining prime dividing this integer, some primitive \(N\)-th root in the residue field annihilates \(\overline{\mathcal F}\). Its degree \(j\) over \(\F_\ell\) is at most \(b\), so \(N\mid\ell^j-1\). This proves the first bound. For \(q=3\), taking a sign so that \(\pm\ell\equiv1\bmod3\), the binomial formula gives \(k\le v_3(\ell\mp1)+v_3(j)\) (the negative choice requires \(j\) even). For \(q=2\) and even \(j\), factor \(\ell^2-1\) and then square successively to obtain
\[
 v_2(\ell^j-1)=v_2(\ell-1)+v_2(\ell+1)+v_2(j)-1 .
\]
For odd \(j\) the valuation is \(v_2(\ell-1)\). Since \(j\le b\) and one of the two neighboring even numbers has valuation one, these imply \(\ell\gg_b N\).
\par At most \(b\) characters can be singular on reduction, and each has dimension two. Hence at most \(2b\) elementary factors at \(\ell\) on the primitive summand are nontrivial. Choose a largest factor for each remaining prime and combine by the Chinese remainder theorem. Their product \(B(k)\) has log at least \((2\varphi(N)\log d-O(1))/(2b)\). Combining separately the \(\ell\mid L\) factors proves the result.
\end{proof}
\par The same factors persist on \(Y(U,k)\). Indeed this connected cover of \(X_k\) has \(q\)-power degree. The sum of lifts on chains followed by projection multiplies by this degree, giving a split injection at every prime dividing the displayed summands. This is why a bound for one cyclic direct factor survives all the refinements.

\section{Filling every step of the chain}
We include the residual argument so that no separability theorem is needed. On \(H_1(S;\F_q)\) the core classes pair to \(r=0\bmod q\), so the two transvections commute and their product is unipotent. Thus \(\psi\) acts with \(q\)-power order on this vector space.
\par The surface has characteristic \(q\)-group quotients separating all elements. To see this, iterate covers corresponding to the kernel of mod-\(q\) abelianization, and use the lifted triangulations. A shortest essential closed edge walk is simple, since cutting at a repeated vertex gives a shorter essential loop. A nonseparating simple curve has nonzero mod-\(q\) class. A separating essential simple curve cuts off two positive-genus pieces with one boundary each. In the next homology cover the graph of lifts of the pieces joined across boundary components is the complete bipartite graph with vertex sets the two mod-\(q\) homologies of the pieces. Indeed the deck group is their direct sum, and each edge is labeled by one pair, since the boundary has zero image. No edge is a bridge. Each lifted curve is therefore nonseparating and fails to lift closed one step later. Projecting any shortest walk of the same length from two levels later would give a shortest essential walk downstairs, which this rules out. The edge systole increases every two levels. The successive kernels are characteristic by construction.
\par On each such finite quotient \(P'\) of \(F\) the induced automorphism has \(q\)-power order. The kernel of the action of \(\operatorname{Aut}(P')\) on the mod-\(q\) abelianization acts freely on tuples lifting a fixed basis, and their number is a \(q\)-power. Each tuple generates since maximal subgroups of finite \(q\)-groups are normal of index \(q\) (induct using a central subgroup of order \(q\)). Thus the kernel has \(q\)-power order, and the induced linear action is a quotient of a unipotent action. The semidirect products with cyclic \(q\)-groups of sufficiently large order, together with the time quotients, separate \(\GG\).
\par Enumerate the normal subgroups of \(q\)-power index and intersect successively, refining to a chain \(U_j\) starting at \(\GG\) with consecutive index \(q\), all normal in \(\GG\). The refinement in a finite \(q\)-group follows by repeatedly taking a central subgroup of order \(q\) inside a nontrivial normal subgroup, using the class equation. This chain is pro-\(q\) cofinal and has trivial intersection. In particular \(o_{U_j}(g_i)\to\infty\) for every word of (6), since each has infinite order.
\par Replace \(f\) by a smaller nondecreasing divergent function if necessary, for example \(\min(\sqrt D,\inf_{x\ge D}f(x))\) on the integers. At fixed \(j\) all sufficiently large \(k\) give the following statements for \(Y(U_j,k)\).
\begin{enumerate}
\item The bounds on the two direct factors and the prime support in Theorem~\ref{B} hold by Proposition~\ref{large}, transfer and \(N\le D\le |{\GG}/{U_j}|N\). The bound for all indicated fields follows from Lemma~\ref{good}.
\item For the first \(j\) primes outside \(qL\) the logarithmic orders are \(\le f(D)\). The normalized logarithmic order at \(q\) is \(\le 1/(j+1)\), and at each divisor of \(L\) it is at most the right side of (7) plus \(1/(j+1)\).
\end{enumerate}
Choose increasing thresholds \(k_j\to\infty\) where these hold for all \(k\ge k_j\). Increase \(k\) one at a time at fixed \(U_j\) until \(k_{j+1}\), then pass to \(U_{j+1}\) at that same \(k\). Start at \(U_0,k=0\). Every move has index one or \(q\) and preserves normality in \(\GG\). Delete repetitions. The resulting chain passes through every degree \(q^i\), is pro-\(q\) cofinal, and has trivial intersection. The bounds now hold at all sufficiently deep levels, and (6)--(7) give the fixed-prime limits. This proves Theorem~\ref{B}.

\section{Scope and finite examples}
The parameter \(s\) is built into the representation in Theorem~\ref{A}. No convergence or oscillation of the normalized multiplicity at a fixed \(s\) is inferred. The pro-\(q\) chain in Theorem~\ref{B} is not asserted to come from an analytic filtration. Its prime bound controls prime divisors of the selected cyclic summand, with no assertion that its order is prime. Neither theorem requires a prior counterexample to a Betti number asymptotic. The comparison with Chen concerns the explicitly cited version.

\subsection{Finite examples from the cyclic part}
For small levels one can compare the primitive determinant with a presentation using only integer edge cycles. Choose a spanning tree in the lifted midline graph. Each non-tree edge together with the tree path back gives one integral cycle, and its non-tree coordinate is one. In these coordinates append the columns of \((g^d)_*-1\) on the cycle generators to the lifted boundaries of the faces. Its cokernel, plus one copy of \(\Z\), is \(H_1(X_k;\Z)\) by (2). The table gives the increase of each indicated multiplicity from \(N/q\) to \(N\).
\begin{center}
\begin{tabular}{ccccc|cc}
\(q\)& \(r\)& \(L\)& \(d\)& \(N\)& \(b_{\Q}(X_k)\)& Added factors of order \(L\)\\ \hline
2&4&3&5&8&6&8\\
2&4&5&3&8&6&8\\
3&6&2&5&9&5&12
\end{tabular}
\end{center}
In each row the ratio of prime-to-\(q\) torsion orders agrees with the prime-to-\(q\) part of \(\mathcal R_k\). The accompanying script also tests the valuations of binomial coefficients in the power step.
\par For a nonabelian test of (6) take the first row and use the order-eight semidirect product \(\F_2^2\rtimes C_2\) with action \((a,b)\mapsto(a+b,b)\). Give \(a_0\) voltage \((1,0)\), the other horizontal edges zero, and all vertical edges \((0,1)\). The time letter acts by the indicated involution. Using the alternating traces on chains and Newton identities to recover the determinant, the second script finds degree \(120\), with top coefficient \(211\bmod 251\) and \(187\bmod 257\). These are the residues of \(3^{60}\), with the two core orders \(2,1\) in each pair. These computations do not test faithfulness or the uniform perturbation argument, and are not used in the proofs.
\noindent AI tools used: ChatGPT
\end{document}